\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,xcolor}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=17pt]{geometry}
\usepackage{hyperref}
\definecolor{ink}{HTML}{162E43}
\definecolor{copper}{HTML}{91411F}
\hypersetup{colorlinks=true,urlcolor=copper,linkcolor=ink,pdfauthor={Daniele Cappello},pdftitle={A stronger De Morgan circuit bound for the Minimum Circuit Size Problem}}
\pdftrailerid{}
\newcommand{\topic}[2]{\par{\color{copper}\sffamily\bfseries #1}\quad{\Large\color{ink}\bfseries #2}\par
\vspace{2pt}{\color{copper}\hrule}\vspace{7pt}}
\newcommand{\hd}[1]{\par\textbf{\color{ink}#1}\enspace}
\newcommand{\lean}[1]{\par{\footnotesize\color{ink}\sffamily LEAN \quad\texttt{#1}}\par}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\bb}{\mathbb F_2}
\newcommand{\ee}{\mathbb E}

\newcommand{\vv}{\mathcal V}
\begin{document}
\thispagestyle{empty}
{\small\color{copper}\sffamily\bfseries UNICO / NOUS \hfill MCSP \quad / \quad 01}\par
\vspace{3pt}{\color{copper}\hrule}\vspace{12pt}
{\LARGE\bfseries\color{ink}
A stronger De Morgan circuit bound\\[4pt] for the Minimum Circuit Size Problem\par}
\vspace{5pt}
{\large Daniele Cappello}\par
{\small\itshape UNICO/NOUS, orchestrated by Daniele Cappello}\par
{\footnotesize\sffamily Research manuscript \quad 1.0 \quad / \quad 24 December 2026}\par
\vspace{7pt}
\hd{Abstract.}
Let $N=2^m$. We prove that every deterministic De Morgan circuit of size $g$ deciding exact $\mathrm{MCSP}_{m,s}$ satisfies $37N\le 18(g+1)+42B$, where $s\ge 4m+1$, $L=\lceil\log_2(m+s+1)\rceil$ and $B=(s+1)(2L+3)$. Both the decider and the represented circuits use binary AND and OR, unary NOT and constants at unit cost, with free inputs and unrestricted reuse. Starting from Artsemyeu's two-corner method, we pair complementary affine tables in a two-colour argument and count states still available after other gates have claimed them. When $B=o(N)$, the leading coefficient improves from $2+1/105$ to $2+1/18$. We give the counting argument and a guide to the Lean formalization.
\hd{Theorem 1.}
Let $m,s,L$ be nonnegative integers. Write
\[
 N=2^m,\quad s\ge4m+1,\quad m+s+1\le 2^L,\quad B=(s+1)(2L+3).
\]
Fix any bijection from the $N$ table positions to $\bb^m$. Every $g$-gate circuit deciding exact $\mathrm{MCSP}_{m,s}$ in the model below satisfies
\[
 \boxed{\quad 37N\ \le\ 18(g+1)+42B.\quad} \tag{1}
\]
Thus $g\ge (2+1/18)N-1-7B/3$. For example, $m=32$, $s=1024$, $L=11$ give $g\ge 8\,828\,484\,094$.
\hd{Model.}
Both circuits use binary AND and OR, unary NOT and constants, each at unit cost. Input wires are free. Outputs may select any wire and reuse is unrestricted. The outer circuit must accept a table exactly when some inner circuit on $m$ inputs of size at most $s$ computes its entries, at every address. Bound (1) concerns the outer circuit.
\lean{Bound18.exact\_mcsp \quad Bound18.example32}

\newpage
\topic{1}{From tables to a boundary}
Write $\mathcal Y$ for the accepted tables. We first prove the bound for any decider with two properties: $\card{\mathcal Y}\le 2^B$ and $\mathcal Y$ contains every affine truth table. Here is why the exact problem has both properties.
\hd{Descriptions.}
Choose one inner circuit for each yes table. Encode its length and its output wire using $L$ bits each. Use $s$ rows with padding; each row takes three bits for one of five operations and two $L$-bit wire indices. Indices fit by the hypothesis on $L$. An identical description reconstructs identical active lines and the same output, hence the same table. Since $2L+s(2L+3)\le B$, the count follows.
\hd{Probes.}
Start with the constant $a_0$. To form $a_0+\sum a_i x_i$ over $\bb$, add each selected input by $(u\lor v)\land\neg(u\land v)$. The cost is at most $1+4m$. Uniform coefficients make any two distinct entries independent fair bits: the two augmented address vectors are linearly independent. Flipping $a_0$ gives the complement.
\hd{Certificates at the corners [1,2].}
Start from the output on $0^N$ and $1^N$. To certify an AND of value one, follow both arguments; at zero follow the first zero. Reverse the rule for OR, follow the only argument of NOT, and stop at constants. A state consists of a wire and a value. At gate $i$ let $v_i$ count required output values and $R_i$ be the set of requested argument states across both traces.
\[
 h=\sum_i\card{R_i}-\card{\bigcup_i R_i},\quad
 \Delta=h+\sum_i(v_i+1-\card{R_i}).
\]
Each summand in parentheses is nonnegative by the pin rule. The union counts every required state except the output state. Cancelling gate states gives $\Delta+\card{I_0}+\card{I_1}=g+1$, where $I_b$ lists the required inputs at corner $b$. Unread inputs can vary freely at that corner, so $N-\card{I_b}\le B$. Thus
\[
 \Delta+2N\le g+1+2B. \tag{2}
\]
\lean{Descrizioni, Affini, Tracce: needInputs\_add\_slack\_eq}

\newpage
\topic{2}{The two-colour lemma}
A boundary consists of positions $J$ and a list of sets $U_i$ with absorbing bits $b_i$. Its width is $W=\card J+\#\{i\}$. Stability means that changing an accepted word preserves acceptance whenever $J$ is fixed and, in each $U_i$, either all bits are fixed or one occurrence of $b_i$ stays in place. Sets may overlap. We show that a stable boundary satisfies
\[
 N\le W+2B. \tag{3}
\]
Fix an affine table $x$. Make the two-element groups edges, with multiplicity. Freeze positions of degree at least two. Freeze a degree-one position if its neighbour is not absorbing. Across $x$ and its complement this charges at most the sum of degrees: a degree-one vertex costs exactly once. Edges with two degree-one ends form a matching. Give their ends opposite colours with independent fair orientations; colour all remaining vertices independently and fairly.

Changing only unfrozen bits of one colour protects every edge. With no absorber both ends are fixed, with one it is fixed, and with two at least one is fixed or the colours differ. For other groups of size $k$, count their absorbers $j$. When $j=0$ freeze all; when $j=1$ freeze that absorber; otherwise choose two absorbers before colouring and freeze one if the colours coincide. The expected cost is at most
\[
 f_k(0)=k,\qquad f_k(1)=1,\qquad f_k(j)=1/2\quad(j\ge2).
\]
For $k\ge4$, checking the cases $j=0,1,2,\ldots,\lfloor k/2\rfloor$ gives
\[
 f_k(j)+f_k(k-j)\le 1+(2j-k)^2/k.
\]
For $k=3$ the sum equals $2+((2j-3)^2-3)/4$. A singleton costs two jointly; the empty set costs zero. Pairwise uniformity gives $\ee(2j-k)^2=k$, so every group costs at most two on average across the two words. Include $J$ at cost $2\card J$. In each word the remaining positions of a single colour give a full accepted subcube, hence number at most $B$. Adding both colours for both words gives $2N\le2W+4B$, proving (3).
\lean{DueColori: pair\_cost, matching, group\_mean, boundary\_two}

\newpage
\topic{3}{Where reuse saves a charge}
In Sections 3 through 6 we give a proof guide to the structural part of (1). The cited Lean lemmas carry the finite set inclusions and injections. The decomposition and trace conventions come from [1,2].
\hd{States.}
Call a gate defective if $v_i+1>\card{R_i}$. Let $A$ be their set and $a=\card A$, so $a+h\le\Delta$. Call a gate a repeated reader if it requests a state also requested by a different gate. At most $2h$ gates are repeated readers: a state with $j\ge2$ readers contributes $j-1$ to $h$, and $j\le2(j-1)$. Otherwise each requested state identifies its parent uniquely, even if the same wire occurs twice among its pins.

\hd{Stops and roots.}
Let $S_b$ consist of gates required with value $1-b$ at corner $b$. A dual gate is an AND or OR required at both corners with the respective corner values. It has a distinguished child, followed on the single-pin trace, and a side child. Outside $A\cup S_0\cup S_1$, mark dual gates whose side child has the wrong value at the single-pin corner. These are the $H$ side anomalies. Put $O=A\cup S_0\cup S_1\cup\{\text{side anomalies}\}$. Dual gates outside $O$ are good. The cut gates comprise $O$ and all repeated readers; the stops are these cut gates and all gate children of $A$.

Take $J$ to be the input wires directly read by stops. At corner zero collect the OR components outside the stops required with value zero; at corner one do the same for AND with value one. For each root take the input positions of its component. Preserving one absorbing input preserves that root's absorbing value. When all component inputs agree, the remaining arguments come from already protected wires. Induction on the acyclic program gives precisely the stability in Section 2; roots are indexed even if their input sets coincide.
\lean{Frontiera: stable\_roots \quad Conteggi: front \quad Foresta: forestRoots}

\hd{One terminal, one colour.}
Let $E$ count good duals outside the stops whose distinguished child is a gate in $O$. The \emph{cut nodes} are the stops together with these $E$ gates. The distinguished child of a good dual outside the cut nodes is required in both states. If it is itself a cut node, it cannot be in $O$, since then its parent would be among the $E$ gates. We count by $D$ the union over both segment types of all such terminal gates (Section 5). If both segment types ended at the same terminal, uniqueness of the reader would identify their last parents. That parent would have to be both AND and OR. This allows a union, rather than a sum with multiplicity, for the terminal charge $D$.
\lean{Terminali: endpoints31 \quad Uscite: exits20 \quad Liberi: exits\_bound18}

\newpage
\topic{4}{The simultaneous count}
Here are the quantities used in the structural estimate. Counts over corners are summed unless specified as unions. Numerical suffixes in typewriter names identify Lean lemmas, not numerical parameters.
\hd{Defects and reversals.}
$u$ counts defective gates with at most one distinct argument; $G$ counts distinct gate children of $A$. Put $d=\sum_b\card{A\cap S_b}$ and $w=\card{A\cap S_0\cap S_1}$. Outside $A$ count the union of reversals by $F$. Among them $R$ are repeated readers. In $S_b\setminus A$ write $M_b,O_b$ for the two-pin and one-pin reversals, respectively. Let $T_b$ consist of those in $O_b$ evaluating to $1-b$ at the other corner. Put $M=\sum_b\card{M_b}$ and $T=\card{T_0\cup T_1}$.

\hd{Side supports.}
Let $Z_v$ contain gates required at corner $v$ with value $v$ and also evaluating to $v$ on the other corner. Set $\vv_b=S_b\cup Z_{1-b}$, $\ell=\card{A\cap(\vv_0\cup\vv_1)}$. Let $V$ count distinct wires read by side anomalies outside the stopped wires; $z$ counts side anomalies among repeated readers outside the flip set. We have $\ell\le a$ and $w\le u$, the latter because reversing twice forces a defective gate to have at most one distinct argument.

Fix $b$, put $v=1-b$, $K_b=Z_v\setminus(A\cup S_b)$, $K=\sum_b\card{K_b}$. Let $H_v$ be the anomalous duals with wrong side value at $b$ (AND for $v=1$, OR for $v=0$), and $h_v$ the part of $h$ on states of value $v$. Count requests for such states over gates in $\vv_b$. Each gate in $H_v$ lies outside $\vv_b$ but requests at least one of its states. The four pairwise disjoint classes of readers give
\[
 2\card{M_b}+\card{O_b}+2\card{K_b}+\card{H_v}\le \card{\vv_b}+h_v .
\]
The support splits into $M_b,O_b,K_b,A\cap\vv_b$. Cancel and sum over $b$, using $h_0+h_1=h$ and $\vv_0\cap\vv_1\subseteq S_0\cap S_1$. A second count keeps only exclusive readers. Together:
\begin{align*}
 H+M+K&\le \ell+w+h,\\
 H+M&\le \ell+w+K+4R+z,\qquad V\le H+K.
\end{align*}
For the second bound discard the fringe $K_b$ as readers. Removing repeated readers costs at most two requests per repeated reversal per corner, plus $z$ for side anomalies. For $V$, each external side wire is either a distinguished child or comes from the fringe (\texttt{side\_cost25}). Multiply the first bound by four, add the second, and use $V\le H+K$:
\[
 4H+V+5M\le5(\ell+w)+4h+4R+z. \tag{4}
\]
\lean{D11: joint\_one22 \quad D14: double20 \quad D19: local\_side18, joint18}

\newpage
\topic{5}{Segments and available wires}
Let $X$ count $J$ and roots directly reached from stops. Reserve the distinguished children of the $E$ gates of Section 3. Outside the cut nodes, link good dual gates to distinguished children of the same kind to form segments (AND for $b=0$, OR for $b=1$). The top has no predecessor along such links. Count by $P$ those tops whose side route reaches a cut gate along selected pins through gates unvisited by the original trace.

At corner $b$, take the union of (i) cut gates except $S_b$ and reserved children, (ii) gate children of $A$ whose state $b$ is not requested by $A$, and (iii) the $E$ gates. Write $C_b$ for its size, $C=C_0+C_1$.
\hd{Two injections.}
Divert the certificate to the side child at each remaining top reached. Let $I$ count inputs absent from the alternative certificate, so $I\le B$. A re-entry is an alternative wire requested in state $b$ by an ordinary parent outside the cut nodes that the alternative trace missed. Charge each re-entry to a hit (a diverted top reached). An ordinary step from a parent seen by both traces would reuse a state with an exclusive reader. The route from a diversion to the first re-entry is deterministic, so re-entries number at most the hits.

Among gates outside the cut nodes required at value $b$ by the ordinary but not the alternative trace, let $j$ branch and $l$ be linear. They request $2j+l$ distinct wires. Distinguished children of hits give one further wire each by exclusivity. These wires fall among the $j+l$ gates, omitted inputs, useful nodes or re-entries. Hence $j\le I+C_b$. Mapping each diverted segment's top (whether hit or not) to the distinguished child at its bottom injects the tops into the $j$ branching gates, the $I$ omitted inputs or reachable terminals: the alternative trace avoids the entire distinguished chain. This costs $2B+C_b$ plus terminals. Add the excluded tops, the entered roots (at most $E$), and $X$; count terminals once as in Section 3:
\[
 W\le 4B+P+C+E+D+X. \tag{5}
\]
\lean{Foresta: card\_altEntry\_le\_hits \quad Percorsi: starts31 \quad Somma: segments19}
\newpage
\topic{5.1}{Seven counts on the same circuit}
The estimates below retain the charges for real wires, not for formal argument slots. The right column gives the exact certificate for each row.
\begin{align*}
 G+u &\le2a &&\texttt{children\_bound}\\
 F &\le d+2M+R &&\texttt{flips21}\\
 T &\le d+M+R &&\texttt{single21}\\
 P+d+2E+2R+2z &\le2a+F+2H+4h &&\texttt{roles18}\\
 C+2d+2R+2u &\le6a+F+2H+4h &&\texttt{use19}\\
 D+R+u+\ell &\le2h+E+2a &&\texttt{exits\_bound18}\\
 X+u+G+2R &\le2a+T+V+4h+2G &&\texttt{external25}
\end{align*}

\hd{The two lists.}
Let $U_b$ count cut gates outside $S_b$ before removing reserved children. Splitting cut gates into defects, nondefective reversals, side anomalies and remaining repeated readers gives
\[
 U_0+U_1\le 2a-d+F+2H+4h-2R-2z.
\]
Indeed each nondefective reversal is absent from at least one list, and at most $2h-R-z$ repeated readers remain after excluding reversals and side anomalies. The $E$ distinguished children are distinct by exclusivity, and present on both lists since both values are requested at their respective corners. Each excluded top at $b$ traces back along its side route to an unreserved member of the opposite list: reversing a clean path identifies its parent from the requested state. Thus $P+2E\le U_0+U_1$. For $C$, adding back the $E$ parents costs at most the number reserved. There are at most $4a-d-2u$ free child states by the two-value pin count, giving the fifth row even if we drop $-2z$.

\hd{Exits.}
A reachable terminal is a remaining repeated reader, one of the $E$ gates, or a child of $A$ for which neither value is requested by its defective parent. The last class has size at most $2a-u-\ell$. For $X$, count external wires by their parents. Defects contribute at most $2a-u-G$, reversals at most $T$, side anomalies at most $V$, other repeated readers at most $2(2h-R)$ and gate children of $A$ at most $2G$. Taking a union can only reduce the sum.
\lean{D4: excluded31 \quad Sovrapposti: remaining18 \quad Congiunti: external25}
\newpage
\topic{6}{Closing the count}
Here are two ways in which the estimates in Section 5 interact. At corner $b$, each nonrepeated reader in $O_b$ requests a gate in $S_b\setminus T_b$. Indeed, membership in $T_b$ would require the same state at the opposite corner; uniqueness forces the same parent although the two selected wires there must differ. Distinct such readers have distinct targets. Since $S_b$ splits into $A\cap S_b$, $M_b$ and $O_b$, cancellation bounds $\card{T_b}$ by $\card{A\cap S_b}+\card{M_b}$ plus the repeated readers of $O_b$. The latter cost at most $R$ overall since $O_0,O_1$ use opposite operations. By \texttt{flip\_gates\_sub}, $F\le M+T$, which gives the second row in Section 5.1. Further, a gate child can serve as a free endpoint only for a state not already claimed. Counting free states across the two corners leaves at most $4a-d-2u$; counting free children for dual endpoints removes at least one potential pin per supported defective gate, with a separate allowance for thin gates. These are counts of unions, so duplicated arguments confer no extra capacity.
\lean{D13: single21 \quad D16: free\_sum19 \quad Liberi: spare\_total18}
\hd{Elimination.}
Insert the last four rows into (5). The $E$ terms cancel. Use $G\le2a-u$ to get
\begin{align*}
 W&\le 4B+14a+14h-5u-\ell-7R-2z\\
   &\hspace{18mm}{}+2F+T-3d+4H+V.
\end{align*}
As $2F+T-3d\le5M+3R$, inequality (4) yields
\[
 W+z+5u\le4B+14a+4\ell+5w+18h.
\]
Apply $w\le u$, $\ell\le a$ and $a+h\le\Delta$. Equations (3) and (2) now give
\[
 N\le W+2B\le6B+18\Delta\le6B+18(g+1+2B-2N).
\]
Rearranging proves (1).
\lean{Diciotto: combine18, affine18, mcsp18 \quad Controllo18: exactTask}

\hd{Sharpness of the arithmetic.}
For any $t,B\ge0$ integral, set $a=d=H=F=T=D=V=\ell=t$, $G=2t$, $P=4t$, $C=7t$, $X=6t$, $W=4B+18t$ and $h=R=u=E=M=w=z=0$. All seven rows, (4) and (5) hold. Thus these scalar constraints alone cannot improve the factor 18. Realizing this tuple by a circuit would be a separate assertion.
\lean{checks/Scalar.lean: Controllo18.saturated, Controllo18.scalarLimit}

\newpage
\topic{7}{Comparison and verification}
With $L=\lceil\log_2(m+s+1)\rceil$ and $s\ge12m+8$, Theorem 1 of [1] gives $422N\le210(g+1)+437B$. Subtracting its real lower bound from ours gives $(29N-159B)/630$. Thus (1) is stronger before rounding when $29N>159B$. For $m=32$ the ceilings are:
\begin{center}
\begin{tabular}{rrr|rr}
 $s$ & $L$ & $B$ & [1] & This work \\ \hline
 1024 & 11 & 25\,625 & 8\,630\,785\,718 & 8\,828\,484\,094\\
 416 & 9 & 8\,757 & 8\,630\,820\,819 & 8\,828\,523\,453\\
 129 & 8 & 2\,470 & out of range & 8\,828\,538\,122
\end{tabular}
\end{center}
The first gain is $197\,698\,376$ gates in a lower bound, not a measured circuit size. The bound is linear in table length when $B=o(N)$.

\hd{Formal scope.}
The companion Lean 4.37.0 development uses a standalone circuit model adapted from [2]. The Mathlib-only specification states exact acceptance directly and has two proof slots. The solution imports neither slot. The two targets passed local Lake statement, definition and axiom checks on separate exports. The permitted axioms are propositional extensionality, choice and quotient soundness. Two Lean modes (default and paranoid) and four other checkers (lean4lean, NanoDa, con-leche and con-ron) accepted the solution export. Changing 37 to 38, or AND to OR, produced the expected mismatches. These are local checks, separate from registry review. The calculation in the column [1] uses the published inequality.
\hd{Contributions and AI use.}
Daniele Cappello conceived and directed the UNICO/NOUS research programme, set its goals and coordinated critical checks. AI systems, principally collaborating Codex sessions, developed the mathematical arguments, Lean proofs and manuscript. The byline indicates research direction; it does not assert personal verification of every proof by the human contributor.
\par{\color{copper}\hrule}\vspace{5pt}
{\small\raggedright
[1] Uladzislau Artsemyeu. \emph{A Super-$2N$ De Morgan Circuit Lower Bound for the Minimum Circuit Size Problem}. \href{https://hexagonmath.org/2612.02342v2}{Hexagon 2612.02342v2}, 2026. Theorem 1 and Appendix A.\par
[2] Uladzislau Artsemyeu and CSLib Frontier contributors. \href{https://github.com/cslib-community/cslib-frontier/tree/c3341895d9f01ffb60f8708d286c55fc92c2fb91/CslibFrontier/Computability/MCSP}{MCSP, revision \texttt{c3341895d9f0}}. \texttt{Restrictions}, \texttt{TwoCornerStructure}, \texttt{MonotoneForest} and \texttt{Segments}. Apache 2.0.\par}
\end{document}